\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[authoryear,round]{natbib}
\usepackage{enumitem,booktabs,longtable}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{url}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\A}{\mathbb A}
\newcommand{\G}{\mathbb G}
\newcommand{\PP}{\mathbb P}
\newcommand{\HH}{\mathbb H}
\newcommand{\Zhat}{\widehat{\Z}}
\newcommand{\Tate}{\widehat{\Z}(1)}

\newcommand{\Kbar}{\overline{K}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\etale}{\'etale}
\newcommand{\cont}{\mathrm{cont}}
\newcommand{\wh}[1]{\widehat{#1}}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Pic}{Pic}

\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\PSL}{PSL}

\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/k-theory-and-galois-groups-workbench}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches}
\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\title{Rational tangents from arithmetic correspondences\\[4pt]
\large Grothendieck's geometric splitting question\thanks{AI-produced. The results were found, proved and written by a run of GPT-6 Astra (OpenAI, ChatGPT Pro
mode) and checked before posting by Claude Opus~5.5 (Anthropic) at effort max; see the closing paragraph for
who proved, wrote and checked what. No human has checked this text. To the extent that any rights exist in it,
they are dedicated to the public domain under CC0~1.0.}}
\author{}
\date{30 November 2026}
\begin{document}
\maketitle
\begin{abstract}
Grothendieck asked how the splittings induced by ordinary tangent vectors
can be distinguished inside a completed Kummer packet. For the projective
line minus three points over a number field, we recognize precisely those
splittings as common images under two open homomorphisms from one finite
cover, with local inertia degrees one and two. The proof uses Mochizuki's
Hom theorem, marked Belyi maps, and the cusp-packet theorem of Stix.
If both homomorphisms are required to be injective, the answer over the
rationals is exactly the two tangents with parameters sixteen and minus
sixteen. More generally, unequal local degrees force the parameter to
be sixteen times a root of unity. For relative curves we identify the
cusp normalizer with the punctured normal-line group under an explicit
homotopy hypothesis. A generic rational tangent then extends uniquely
whenever its section extends. The full generic arithmetic marking
determines the geometric subset, whereas a concrete automorphism of an
unmarked relative curve diagram does not preserve it. Finally we compute
the unit defect in a local test and the exact idelic gluing obstruction
over the rationals.
\end{abstract}

\section{Grothendieck's question and the results}
\label{sec-tangents-intro}

This paper, in the series \emph{The Galois theory of the tower, II:
sections and points}, concerns the distinction between a rational tangent
vector and a section at a rational cusp. Grothendieck makes that
distinction in \emph{La Longue Marche \`a travers la th\'eorie de Galois},
cote~149, manuscript p.~42, scan~85, after discussing the relative
normalizer extension and its generic arithmetic marking in scans~79--84
\citep{grothendieck}. He asks for a description of the geometric
splittings in terms of the profinite description of the geometry.
The existence of a splitting and the recognition of a geometric
splitting are different problems.

Here is the distinction over a number field $K$. At a rational cusp of a
hyperbolic curve, nonzero tangent vectors form a torsor under $K^\times$.
All conjugacy classes of cusp sections form a torsor under
\[
 \wh{K^\times}:=\varprojlim_{n\geq1}K^\times/(K^\times)^n
       \simeq H^1(G_K,\Tate),
 \qquad G_K=\Gal(\Kbar/K).
\]
The transition maps are the natural quotient maps, and the index set is
ordered by divisibility. The Kummer map
$\kappa_K:K^\times\to\wh{K^\times}$ is injective. Its image is
proper. The word \emph{geometric} below means that the parameter lies
in this ordinary multiplicative group. It does not mean every section
of a cusp normalizer. We use the full profinite fundamental group
throughout.

Put $U_K=\PP^1_K\setminus\{0,1,\infty\}$, with its standard
coordinate $z$, and let
\[
 E_K=\pi_1(U_K),\qquad
 \Delta_K=\pi_1(U_{\Kbar}),\qquad
 1\longrightarrow\Delta_K\longrightarrow E_K
       \longrightarrow G_K\longrightarrow1.
\]
Base points are chosen compatibly; changing them has the usual
geometric inner ambiguity. Fix a lift of the cusp $0$ and its inertia
subgroup $I_0\subset\Delta_K$. The normalizer $N_{E_K}(I_0)$ maps
onto $G_K$ with kernel $I_0\simeq\Tate$. Write $s_t$ for the
section induced by the tangent vector $v$ with $dz(v)=t\in K^\times$.
Its coordinate, relative to $s_1$, is $\kappa_K(t)$.

If $H\subset E_K$ is an open subgroup mapping onto $G_K$, its
corresponding finite \etale{} cover is geometrically connected.
A \emph{cusp inertia subgroup} of $H$ is an intersection
$H\cap aI_i a^{-1}$, where $I_i$ is one of the three peripheral
inertia subgroups and $a\in\Delta_K$. Thus the term refers to a
closed subgroup, not merely its conjugacy class. The peripheral
classes can also be recognized by the established cyclotomic-normalizer
criterion, recalled in Section~\ref{sec-tangents-packets}.

\begin{maintheorem}[Two open homomorphisms]
\label{thm-tangents-twohom}
Let $K$ be a number field and let
$s:G_K\to N_{E_K}(I_0)$ be a continuous section. Its geometric
conjugacy class is $[s_t]$ for some $t\in K^\times$ if and only if
there are an open subgroup $H\subset E_K$ mapping onto $G_K$,
a cusp inertia subgroup $J\subset H$, a continuous section
$\sigma:G_K\to N_H(J)$, and continuous open homomorphisms
$p,q:H\to E_K$ over $G_K$, such that
\begin{equation}\label{eq-tangents-twohom}
 \begin{gathered}
 p|_J:J\xrightarrow{\sim}I_0,\qquad
 q(j)=p(j)^2\quad(j\in J),\\
 [p\sigma]=[q\sigma]=[s]
       \quad\text{modulo conjugation by }\Delta_K.
 \end{gathered}
\end{equation}
No geometricity condition is imposed on $\sigma$.
The same test after restriction to some finite extension of $K$
is equivalent to the test over $K$.
For every prescribed $t\in K^\times$, the data $H,J,p,q$ can be
chosen so that the common image in \eqref{eq-tangents-twohom}, as
$\sigma$ varies in that cusp packet, is uniquely $[s_t]$.

The inputs are the open Hom theorem for hyperbolic curves over number
fields, the marked Belyi theorem, and the injectivity of cusp packets.
No surjectivity assertion in the section conjecture is assumed.
\end{maintheorem}

Theorem~\ref{thm-tangents-twohom} gives a relation entirely in the
arithmetic tripod and its open subgroups. It recognizes the ordinary
tangents even though the source section ranges over a whole completed
packet. Allowing open maps is essential for this particular relation.

\begin{maintheorem}[The finite \etale{} restriction]
\label{thm-tangents-finite}
In Theorem~\ref{thm-tangents-twohom}, over $\Q$, require in addition
that $p$ and $q$ be injective. The selected classes are exactly
$[s_{16}]$ and $[s_{-16}]$.

Over an arbitrary number field $K$, every common image selected by
this restricted test has parameter in $16\mu(K)$, where $\mu(K)$
denotes the roots of unity in $K$. The same inclusion holds if the
local inertia degrees $1,2$ are replaced by any unequal positive
integers $d,e$, with both maps injective and open and with the same
common-image equation. In particular the union of all these tests
over $\Q$ still gives exactly $[s_{16}]$ and $[s_{-16}]$.

The injectivity condition is equivalent to the two reconstructed
maps of curves being finite \etale. The normalization of the number
$16$ is the coordinate $z$ on $U_K$ fixed above.
\end{maintheorem}

There is no claim here that every element of $16\mu(K)$ occurs over
every number field. Nor does an equal-degree test have this conclusion:
taking $p=q$ makes every section in the chosen packet a common image.
Section~\ref{sec-tangents-finite} proves the unequal-degree statement
without dividing by $e-d$ in a completed multiplicative group.

The relative question asks whether the analogous geometric subset is
preserved by automorphisms of a diagram of profinite groups. A boundary
section of a smooth relative curve has a normal line $V$; a nowhere-zero
section of $V$ gives a section of its punctured-line fundamental group.
Theorem~\ref{thm-tangents-relative} identifies that group with a cusp
normalizer under a stated homotopy hypothesis. The following example
shows why the precise marking of the diagram matters.

\begin{maintheorem}[An unmarked relative diagram]
\label{thm-tangents-unmarked}
Let
\[
 S=\Spec\Q[t,t^{-1}],\qquad
 U=S\times_{\Q}U_{\Q},
\]
and mark the relative cusp $0$, its inertia $I$, and the constant
normal basis $b_0$. Set $\Pi=\pi_1(U)$, $G=\pi_1(S)$ and
$N=N_\Pi(I)$. The diagram
\[
 I\subset N\subset\Pi\longrightarrow G\longrightarrow G_{\Q},
\]
together with the section $G\to N$ from $b_0$ and the section
$G_{\Q}\to G$ from $t=1$, has an automorphism which fixes $I$ and
$G_{\Q}$ pointwise but sends the class induced by $t b_0$ to a
class induced by no nowhere-zero global normal vector.
The automorphism is permitted to act nontrivially on $G$.
\end{maintheorem}

Consequently these data do not support an isomorphism-invariant rule
selecting exactly the global geometric tangents. In contrast,
Proposition~\ref{prop-tangents-marked} proves functorial recognition
when the diagram includes the generic Galois group, its map to $G$,
and its restriction to the Galois group of an identified number field.
Its principal geometric step is
Theorem~\ref{thm-tangents-generic}: a generic rational vector whose
section extends to a normal base extends uniquely as a nowhere-zero
global vector. That step needs no finite-generation assumption on
the Picard group.

\subsection{Earlier work and the division of credit}

Deligne constructs tangential base points and their relative
specialization functor \citep[\S\S15.19 and 15.26]{deligne}.
Hoshi, Matsumoto and Nakayama give a recent log-geometric formulation
of tangential morphisms, their composition and their dependence on a
first-order conormal basis \citep[Propositions~1--4 and Remark~1]{hmn}.
That construction starts from geometric tangential data; the question
here is how to recognize their image among all cusp sections.
Stix develops Nakamura's description of inertia and cusp sections:
the packet is a Kummer torsor, its map to the full section set is
injective under the applicable arithmetic hypotheses, and peripheral
inertia is group-theoretically recognizable
\citep[Propositions~11 and 16; Theorems~17 and 30]{stix}.
These results describe the whole packet. They do not identify its
ordinary tangent subset by the relation of
Theorem~\ref{thm-tangents-twohom}.

Mochizuki's Hom theorems reconstruct dominant maps of hyperbolic curves
from open homomorphisms, and reconstruct regular function fields from
their marked Galois groups \citep[Theorems~A and B; Theorems~16.5
and 17.1]{mochizuki}. We use these theorems as established inputs.
Scherr and Zieve's marked Belyi theorem places a suitable source curve
inside a finite \etale{} cover of the tripod
\citep[Theorem~1.1]{scherrzieve}. The new recognition relation results
from combining those inputs with an exact comparison of two local
Kummer maps. The finite \etale{} calculation uses the classical
uniformization of the tripod and its lambda expansion, in the
normalization of \citet[\S1, equation~(1.0.2)]{cdt}; it does not use
their unbounded-denominators theorem.
Filom classifies pairs of Belyi functions with a common boundary which
generate the source function field \citep[Theorem~3.1 and proof,
pp.~415--417]{filom}. His proof uses the rational commensurator of
the level-two group. Our coefficient calculation uses that classical
commensurator but needs no function-field generation assumption; it
extracts an arithmetic condition on a common section image.

Wickelgren computes lower-central-series obstructions to sections and
the Kummer coordinates of rational tangential points
\citep[\S\S3.3--3.5, Corollary~3.12 and Lemma~3.16]{wickelgren}.
Those obstructions concern images in nilpotent quotients. The present
recognition theorem instead tests a given full cusp section by
homomorphisms of full arithmetic curve groups.
The relative marked statement below is a consequence of the known
Hom theorems together with a generic-to-global argument; it is not
a new field reconstruction theorem. The unmarked example shows a
specific failure of functorial recognition after the generic marking
is omitted.

The cohomological facts needed to pass from ordinary units to their
power completion are standard Kummer theory and Jannsen's
continuous-cohomology comparison. We state the relevant limit
hypotheses in Section~\ref{sec-tangents-lines}. Section~\ref{sec-tangents-local}
computes the resulting local arithmetic tests explicitly, including
the unit ambiguity over a general number field and the restriction
on valuation support in idelic gluing over $\Q$.

\subsection{Proof overview}

The main difficulty in Theorem~\ref{thm-tangents-twohom} is that the
unknown source section is allowed a completed Kummer parameter.
The Hom theorem turns the group maps into two maps of curves.
Near the selected cusp they have the forms $a u+\cdots$ and
$b u^2+\cdots$. A source parameter $\beta$ therefore has images
$\kappa_K(a)+\beta$ and $\kappa_K(b)+2\beta$. Equality forces
$\beta=\kappa_K(a/b)$ and common image $\kappa_K(a^2/b)$.
Conversely, the maps $u$ and $u^2/t$ have unique common tangent
image $t$. A marked Belyi map embeds their domain into the one
arithmetic tripod. The complete argument is in
Section~\ref{sec-tangents-twohom}.

For Theorem~\ref{thm-tangents-finite}, injectivity first forces the
maps to be finite \etale, by Euler characteristic and
Riemann--Hurwitz. Their complex uniformizations differ by a rational
projective transformation commensurating the level-two modular group.
At a common cusp the leading coefficient of lambda is $16$.
Eliminating the source parameter leaves a torsion class after
subtracting $\kappa_K(16)$. The torsion in $\wh{K^\times}$ is
exactly $\mu(K)$, so every common image lies in $16\mu(K)$.
Two degree-two maps give each sign over $\Q$; see
Section~\ref{sec-tangents-finite}.

For Theorem~\ref{thm-tangents-unmarked}, the product curve group has
two separate geometric factors. Scaling the base inertia by a
profinite unit preserves the diagram and its constant splittings.
It changes the slope of the tangent $t b_0$ from an integer to a
nonintegral profinite integer. Global units of $\Q[t,t^{-1}]$ have
integer slopes, so none realizes the new section. In the marked
setting, all-exponent Kummer ramification makes the orders of a
generic tangent coefficient vanish at every prime divisor of the
base. Normality then extends the coefficient and its inverse.
Sections~\ref{sec-tangents-relative} and~\ref{sec-tangents-marking}
give these arguments.

\section{Cusp packets and tangent coordinates}
\label{sec-tangents-packets}

This section fixes the local conventions and the arithmetic facts used
to interpret the correspondence relation.
For a field $F$ of characteristic zero write $T=\Tate$ with its
cyclotomic $G_F$-action. Cohomology of profinite groups with this
coefficient means continuous cohomology. Multiplication in a field is
written additively after applying $\kappa_F$.

\begin{proposition}[Known cusp-packet facts]
\label{prop-tangents-packet}
Let $X/F$ be a smooth hyperbolic curve, with $F$ finitely generated
over $\Q$, and let $c$ be an $F$-rational point of its boundary.
For a lift of $c$, let $I_c$ denote its inertia. Then
\[
 1\longrightarrow I_c\simeq T\longrightarrow N_{\pi_1(X)}(I_c)
       \longrightarrow G_F\longrightarrow1
\]
is the cusp decomposition extension. A nonzero $F$-rational tangent
splits it. Its $I_c$-conjugacy classes of sections form a torsor under
$H^1(G_F,T)$ and inject into the geometric conjugacy classes of
sections of $\pi_1(X)\to G_F$. Distinct rational cusps have disjoint
packets. In the geometric group, $I_c$ is self-normalizing; the
normalizer of any nontrivial closed subgroup of $I_c$ is the same
cusp normalizer in the corresponding arithmetic group.
\end{proposition}

These are the normalizer and packet results of
\citet[Proposition~11, p.~7; Proposition~16, Theorem~17 and
Remark~18, p.~8]{stix}, with the finitely generated characteristic-zero
hypotheses in force. We shall also use the recognition of peripheral
inertia from the cyclotomic action in an open normalizer
\citep[Theorem~30 and Corollaries~31--32, pp.~11--12]{stix}.
Thus the peripheral subgroups in the main theorem may be specified
by these intrinsic properties. Their orientation is the Kummer
orientation arising from a local parameter.

\begin{lemma}[Kummer injectivity and torsion]
\label{lem-tangents-kummer}
If $F$ is finitely generated over $\Q$, then
$\kappa_F:F^\times\to\wh{F^\times}$ is injective and
$T^{G_F}=0$. If $K$ is a number field, the torsion subgroup of
$\wh{K^\times}$ is exactly $\kappa_K(\mu(K))$.
\end{lemma}
\begin{proof}
Let $k$ be the algebraic closure of $\Q$ in $F$; it is a number
field. Choose a normal projective $k$-model of $F$. If
$x\in\bigcap_n(F^\times)^n$, its order at every prime divisor is
divisible by every positive integer and hence is zero. A normal
noetherian domain is the intersection of its height-one localizations
inside its fraction field \citep[Tag~031T]{stacks}. Applying this
fact on affine opens to $x$ and $x^{-1}$ shows that they are global
regular functions on the projective model. They therefore lie in
$k$; the constant field is algebraically closed in $F$. Every
$n$th root of $x$ lying in $F$ is algebraic over $k$ and hence
also lies in $k$. Its finite-prime orders vanish. Dirichlet's unit
theorem \citep[Theorem~5.1]{milneant} now places $x$ in the
intersection of all power subgroups of the finitely generated group
$\mathcal O_k^\times$, which is $\{1\}$. This proves injectivity.
The roots of unity of $F$ belong to $k$ and form a finite group.
There is consequently no nonzero compatible system of roots of unity
fixed by $G_F$, which proves $T^{G_F}=0$.

For the torsion assertion, the valuation sequence identifies
$K^\times/\mu(K)$ as an extension of the free abelian group of
principal fractional ideals by the free abelian group
$\mathcal O_K^\times/\mu(K)$. The extension splits because its
quotient is free. Thus $K^\times=\mu(K)\times B$ for a free
abelian group $B$, possibly of infinite rank. If $(e_i)$ is a basis,
the coordinate maps embed
\[
 \wh B=\varprojlim_n B/nB\ \longrightarrow\prod_i\Zhat.
\]
Indeed zero in every coordinate implies zero in the direct sum
$B/nB$ for each $n$. The target is torsion-free. Since
$\wh{K^\times}=\mu(K)\times\wh B$, all its torsion is in
$\mu(K)$, independently of the chosen splitting.
\end{proof}

\begin{lemma}[The local map on a packet]
\label{lem-tangents-localmap}
Let $f:X\to Y$ be a dominant morphism of smooth curves over a
characteristic-zero field $F$, and suppose a rational boundary point
$c$ maps to a rational boundary point $d$. For parameters $u$ at $c$
and $z$ at $d$, write
\[
 f^*z=a u^m(1+uA(u)),\qquad a\in F^\times,\quad m>0.
\]
On Kummer packet coordinates the induced map is
\begin{equation}\label{eq-tangents-localmap}
 \beta\longmapsto\kappa_F(a)+m\beta.
\end{equation}
Inertia maps by multiplication by $m$. A tangent with $du(v)=t$
has parameter $\kappa_F(t)$; a conormal parameter changed from $u$
to $a u$ changes its reference section by $-\kappa_F(a)$.
\end{lemma}
\begin{proof}
Orient inertia by $\zeta:u^{1/n}\mapsto\zeta_nu^{1/n}$ and
use $\kappa_F(a)(g)=g(a^{1/n})/a^{1/n}$. In $F[[u]]$ the unit
$1+uA(u)$ has a unique $n$th root with constant term one.
Its coefficients are determined successively, since at each step
the new coefficient is multiplied by the invertible integer $n$.
The tower of roots of $f^*z$ is therefore, up to this uniquely
normalized factor, the product of roots of $a$ and the $m$th powers
of roots of $u$. Galois action on this product gives
\eqref{eq-tangents-localmap} at every level and in the inverse limit.
The geometric action gives multiplication by $m$ on inertia.

The section fixing roots of $a u$ differs from the section fixing
roots of $u$ by $-\kappa_F(a)$. A tangent $du(v)=t$ uses the
normalized coordinate $u/t$ and hence has class $+\kappa_F(t)$.
This also shows that higher terms in a change of parameter do not
affect the tangent class. The construction is the local form of
Deligne's tangential specialization \citep[\S15]{deligne}.
\end{proof}

\begin{proposition}[The isolated extension]
\label{prop-tangents-bare}
For a number field $K$, automorphisms of $T\rtimes G_K$ inducing
the identity on both $T$ and $G_K$ act transitively on its
$T$-conjugacy classes of sections. In particular this isolated
extension does not determine its ordinary tangent subset invariantly.
\end{proposition}
\begin{proof}
If $b:G_K\to T$ is a continuous cocycle, the formula
\[
 (a,g)\longmapsto(a+b(g),g)
\]
defines a continuous group automorphism, with inverse obtained by
replacing $b$ by $-b$. The cocycle identity is exactly the condition
that it preserve multiplication. It sends the zero section to the
class of $b$. Thus the action is transitive.
The ordinary subset is proper. For example, a nonintegral
$\alpha\in\Zhat$ defines $2^\alpha\in\wh{\Q^\times}$,
whose $2$-adic prime valuation in $\Zhat$ is $\alpha$, so it is not
the class of a rational number. For any number field one can use a
nonintegral profinite exponent on an element with nonzero valuation;
choose the exponent so that this valuation is not an ordinary integer.
The same transitivity therefore moves an ordinary parameter outside
the ordinary subset. This concerns the isolated extension; the full
curve group in Theorem~\ref{thm-tangents-twohom} supplies more data.
\end{proof}

\section{The two-map recognition theorem}
\label{sec-tangents-twohom}

We prove Theorem~\ref{thm-tangents-twohom} by translating its group
relation into a comparison of two local coefficients.

\begin{proof}[Proof of Theorem~\ref{thm-tangents-twohom}]
The open subgroup $H$ corresponds to a connected finite \etale{}
cover $V\to U_K$. Since $H\to G_K$ is onto, $V$ is
geometrically connected. Its chosen cusp inertia $J$ is the inertia
of a boundary point $c$ of the smooth completion $\overline V$.
The section $\sigma$ normalizes $J$ and maps onto $G_K$, so $c$
is $K$-rational by the decomposition-group description in
Proposition~\ref{prop-tangents-packet}.

Mochizuki's open Hom theorem realizes $p$ and $q$, up to their
geometric inner ambiguity, as dominant $K$-morphisms
\[
 P,Q:V\longrightarrow U_K
\]
\citep[Theorem~A, p.~3; Theorem~16.5 and the following full
profinite statement, p.~86]{mochizuki}.
They extend to the smooth proper completions. Their nontrivial
inertia images imply $P(c)=Q(c)=0$: a map extending to an interior
point kills the corresponding local inertia. Their inertia indices
are the positive local degrees. A $K$-rational parameter $u$ at $c$
therefore gives
\[
 P=a u(1+uA(u)),\qquad Q=b u^2(1+uB(u)),
       \qquad a,b\in K^\times.
\]

Let $\beta\in\wh{K^\times}$ be the parameter of $\sigma$ relative
to the tangent $du=1$. Both image sections belong to the packet at
$0$, because they normalize a nontrivial subgroup of $I_0$.
Lemma~\ref{lem-tangents-localmap} gives their parameters as
$\kappa_K(a)+\beta$ and $\kappa_K(b)+2\beta$.
Packet injectivity in Proposition~\ref{prop-tangents-packet} turns
the equality of geometric conjugacy classes into equality of these
parameters. Thus
\begin{equation}\label{eq-tangents-elimination}
 \beta=\kappa_K(a/b),\qquad [s]=[s_{a^2/b}].
\end{equation}
This proves the implication from the relation to an ordinary tangent.
In particular the source parameter is forced to be ordinary; it was
not an assumption on $\sigma$.

Conversely fix $t\in K^\times$ and put
\[
 W=\PP^1_K\setminus
    \bigl(\{0,1,\infty\}\cup\{u:u^2=t\}\bigr).
\]
The functions $P(u)=u$ and $Q(u)=u^2/t$ define dominant maps
$W\to U_K$. At $u=0$ their local degrees are one and two, and
the tangent of value $t$ has common image of value $t$.
The finite complement of $W$ is Galois-stable, including when the
roots of $u^2=t$ are not rational. By the marked Belyi theorem
\citep[Theorem~1.1]{scherrzieve}, there is a finite map
$b:\PP^1_K\to\PP^1_K$ whose branch values lie in
$\{0,1,\infty\}$ and which sends every point of this complement
into that set. Consequently
\[
 V=b^{-1}(U_K)\subset W,
       \qquad b:V\longrightarrow U_K
\]
is a geometrically connected finite \etale{} cover. It places
$\pi_1(V)$ inside $E_K$ as an open subgroup $H$ mapping onto
$G_K$. The cusp at $u=0$, its inertia $J$, and its tangent of
value $t$ give the required section $\sigma$.

The induced maps $p,q:H\to E_K$ are open. For $P$, the map is
the open immersion $V\subset U_K$, which is surjective on
fundamental groups. For $Q$, it factors as the open immersion
\[
 V\subset\PP^1_K\setminus\{0,\infty,u^2=t\}
\]
followed by the finite \etale{} degree-two map $u\mapsto u^2/t$.
An open immersion of normal curves is surjective on fundamental
groups because every connected finite \etale{} cover remains connected
on a nonempty open subset. A finite \etale{} map has open image.
Both maps are therefore open over $G_K$.
Their inertia maps are exactly those in
\eqref{eq-tangents-twohom}. The ramification of $b$ at $0$ does
not enter these two inertia degrees; those are the degrees of
$P,Q$.

For these fixed maps, the common-image equation is
$\beta=\kappa_K(1/t)+2\beta$, so its only source parameter is
$\kappa_K(t)$ and its only image is $[s_t]$. This proves the
prescribed-image assertion as well as the converse. Geometric
changes of paths conjugate the subgroups and maps and do not
alter the relation. After two inertia representatives have been
aligned, a remaining geometric conjugator preserving their cusp
lies in $I_0$, by Proposition~\ref{prop-tangents-packet}; it acts
trivially on $I_0$ and preserves the displayed inertia equations.

It remains to prove descent. Suppose the relation holds after a
finite extension, and enlarge it to a finite Galois extension
$L/K$. The implication already proved over $L$ gives
\[
 \operatorname{res}_{L/K}(\alpha)=\kappa_L(v),
       \qquad v\in L^\times,
\]
where $\alpha$ is the coordinate of $s$. The left-hand side is
$\Gal(L/K)$-invariant. Lemma~\ref{lem-tangents-kummer} implies
$\gamma(v)=v$ for every $\gamma\in\Gal(L/K)$, so $v\in K^\times$.
Restriction $H^1(G_K,T)\to H^1(G_L,T)$ is injective. To see
this directly, adjust a cocycle by a coboundary so that it vanishes
on $G_L$. The cocycle identity then makes each of its values fixed
by $G_L$. Those fixed values vanish by
Lemma~\ref{lem-tangents-kummer}. Thus $\alpha=\kappa_K(v)$,
and the construction over $K$ gives the required relation.
Restriction of a relation over $K$ gives one over every finite
extension by base change, which proves the other implication.
\end{proof}

\begin{example}[A witness for the tangent two]
\label{ex-tangents-two}
Over $\Q$ take
\[
 b(u)=2u^2-u^4,\qquad P(u)=u,\qquad Q(u)=u^2/2.
\]
The derivative $b'(u)=4u(1-u^2)$ shows that its finite branch
values are $0,1$; infinity supplies the third. Moreover
\[
 b^{-1}\{0,1,\infty\}
   =\{0,1,-1,\sqrt2,-\sqrt2,\infty\}.
\]
Deleting these six points gives a finite \etale{} cover of $U_\Q$
and a common domain for $P,Q$. At zero the leading coefficients
are $1$ and $1/2$, so \eqref{eq-tangents-elimination} gives the
unique common image $s_2$. All these assertions follow directly
from the displayed polynomial identities.
\end{example}

\section{What finite \etale{} correspondences can recognize}
\label{sec-tangents-finite}

The restriction in Theorem~\ref{thm-tangents-finite} is governed by
the complex uniformization of the tripod. We first justify the
translation from an injective group map to a covering of curves.

\begin{lemma}[Injective open Hom maps]
\label{lem-tangents-injective}
Let $V,W$ be smooth affine hyperbolic curves over a number field $K$.
A dominant morphism $f:V\to W$ inducing an injective open map on
arithmetic fundamental groups is finite \etale. Conversely every
finite \etale{} morphism induces such a map.
\end{lemma}
\begin{proof}
The open image of $\pi_1(V)$ defines a connected finite \etale{} cover
$W'\to W$. Since $f_*$ has that image, the finite-cover lifting
criterion gives a lift $r:V\to W'$. Its map on arithmetic
fundamental groups, and therefore on geometric fundamental groups,
is an isomorphism. The latter groups are free profinite of ranks
$1-\chi(V)$ and $1-\chi(W')$, by the presentation of affine
curve groups \citep[Expos\'e~XIII, Corollaire~2.12]{sgaone}.
Their ranks agree, so $\chi(V)=\chi(W')<0$.

Extend $r$ to the smooth proper completions, with degree $a\geq1$.
The inverse image of the boundary of $W'$ is contained in the
boundary of $V$. Let $R_{\mathrm{int}}$ be the total ramification
degree over interior points of $W'$, including ramification at any
deleted source point, and let $m$ count the additional deleted source
points mapping to that interior. Riemann--Hurwitz
\citep[Tag~0C1D]{stacks}, followed by subtraction of the boundary
cardinalities, gives
\begin{equation}\label{eq-tangents-euler}
 \chi(V)=a\chi(W')-R_{\mathrm{int}}-m.
\end{equation}
For completeness, if $r'$ is the number of target boundary points,
the sum of ramification indices over them is $a r'$; subtracting
their number of preimages cancels exactly the boundary part of
Riemann--Hurwitz. The $m$ further deletions account for the remaining
term. All quantities other than $\chi(W')$ on the right of
\eqref{eq-tangents-euler} are nonnegative. Equality of the two Euler
characteristics implies
$R_{\mathrm{int}}+m=(a-1)\chi(W')$, hence $a=1$ and
$R_{\mathrm{int}}=m=0$. The proper map is then an isomorphism and
the open boundaries agree. Thus $r$ is an isomorphism and $f$ is
finite \etale. The converse is the finite-cover correspondence.
\end{proof}

\begin{lemma}[The coefficient relation at a common cusp]
\label{lem-tangents-coefficients}
Let $P,Q:V\to U_K$ be finite \etale{} maps, and suppose a
$K$-rational cusp $c$ maps to $0$ under both. If a $K$-rational
parameter $u$ at $c$ gives
\[
 P=A u^d+O(u^{d+1}),\qquad Q=B u^e+O(u^{e+1}),
       \qquad A,B\in K^\times,
\]
then
\begin{equation}\label{eq-tangents-coefficients}
 A^e/B^d=16^{e-d}\xi\quad\text{for some }\xi\in\mu(K).
\end{equation}
\end{lemma}
\begin{proof}
Fix an embedding $K\hookrightarrow\C$. Let
$\Gamma=\overline\Gamma(2)\subset\PSL_2(\R)$ denote the image
of the principal congruence group of level two. In the standard
uniformization,
\begin{equation}\label{eq-tangents-lambda}
 U_K(\C)=\Gamma\backslash\HH,\qquad
 z=\lambda(\tau)=16q+O(q^2),\qquad q=e^{\pi i\tau}.
\end{equation}
The product expansion and normalization appear in
\citet[\S1, equation~(1.0.2)]{cdt}. The covering $P$ identifies the
universal cover of $V(\C)$ with $\HH$ and its deck group with
a finite-index subgroup $\Lambda\subset\Gamma$. A lift of the
second covering is an automorphism of $\HH$, so
\[
 Q(\tau)=\lambda(\alpha\tau),\qquad
       \alpha\in\PSL_2(\R),
\]
and $\alpha\Lambda\alpha^{-1}$ is also of finite index in
$\Gamma$. Thus $\alpha$ commensurates $\Gamma$.

We give the commensurator calculation needed here. The fixed points
of parabolic elements of $\Gamma$ are exactly $\PP^1(\Q)$.
An integral parabolic matrix has a rational eigenline. Conversely
every rational point is the image of infinity under an element of
$\PSL_2(\Z)$, and a positive power of the conjugate of an integral
translation lies in $\Gamma$. Passing to a finite-index subgroup
does not change this set of parabolic fixed points, since a positive
power of each group element belongs to that subgroup. A commensurator
therefore permutes $\PP^1(\Q)$. In particular its images of
$0,1,\infty$ are three distinct rational projective points. The
unique projective transformation with those images has rational
coefficients, so
\[
 \alpha\in\PGL_2^+(\Q).
\]
Conversely a positive-determinant rational matrix commensurates
$\PSL_2(\Z)$: the lattices $\Z^2$ and its image are
commensurable, and their simultaneous stabilizer has finite index
in both lattice stabilizers. Intersecting with the finite-index
subgroup $\Gamma$ proves that the commensurator is precisely
$\PGL_2^+(\Q)$.

The cusp $0$ of $U_K$ is represented by infinity in
\eqref{eq-tangents-lambda}. Since $P(c)=Q(c)=0$, change the two
covering lifts by elements of $\Gamma$ so that the chosen lift of
$c$ is infinity and $\alpha(\infty)=\infty$. We may thus write
\[
 \alpha\tau=a\tau+b,\qquad a\in\Q_{>0},\quad b\in\Q.
\]
The width of the source cusp is $2d$, so its analytic parameter is
$q_c=e^{\pi i\tau/d}$. The local degree of $Q$ implies $a=e/d$.
With $\zeta=e^{\pi i b}$ we obtain
\[
 P=16q_c^d+O(q_c^{2d}),\qquad
 Q=16\zeta q_c^e+O(q_c^{2e}).
\]
Here $\zeta$ is a root of unity. Write
$q_c=\gamma u+O(u^2)$, where $\gamma\in\C^\times$ need
not be algebraic. Then $A=16\gamma^d$ and
$B=16\zeta\gamma^e$, so the change of parameter cancels from
\[
 A^e/B^d=16^{e-d}\zeta^{-d}.
\]
The left side and $16^{e-d}$ lie in $K$, hence
$\xi=\zeta^{-d}$ belongs to $\mu(K)$. This proves
\eqref{eq-tangents-coefficients}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-tangents-finite}]
The Hom theorem gives maps $P,Q:V\to U_K$ as in the proof of
Theorem~\ref{thm-tangents-twohom}. Lemma~\ref{lem-tangents-injective}
proves that the additional group hypothesis is exactly that both
maps be finite \etale. It also makes
$q\circ p^{-1}:p(H)\to q(H)$ an isomorphism of open arithmetic
subgroups.

Allow local degrees $d,e>0$ with $d\ne e$. Let $\beta$ be the
source packet parameter and $\alpha$ the common target parameter.
By Lemma~\ref{lem-tangents-localmap},
\[
 \alpha=\kappa_K(A)+d\beta=\kappa_K(B)+e\beta.
\]
Multiplying the first equality by $e$ and the second by $d$ and
subtracting, Lemma~\ref{lem-tangents-coefficients} gives
\begin{equation}\label{eq-tangents-torsion}
 (e-d)\bigl(\alpha-\kappa_K(16)\bigr)=\kappa_K(\xi),
       \qquad\xi\in\mu(K).
\end{equation}
The right-hand side has finite order. Since $e-d\ne0$, the element
$\alpha-\kappa_K(16)$ has finite order as well. By
Lemma~\ref{lem-tangents-kummer}, it belongs to
$\kappa_K(\mu(K))$. Hence every common image is an ordinary
tangent of parameter in $16\mu(K)$. No cancellation of an integer
in the completion has been used.

Over $\Q$, the only possible parameters are $16$ and $-16$.
Both occur on
\[
 V=\PP^1_{\Q}\setminus\{0,1,-1,\infty\},\qquad
 P(u)=\frac{4u}{(1+u)^2},\quad
 Q_+(u)=u^2,\quad Q_-(u)=\frac{u^2}{u^2-1}.
\]
For $P$, the inverse images of $0,1,\infty$ are respectively
$\{0,\infty\}$, $\{1\}$, $\{-1\}$, with the latter two
points double. For $Q_+$ they are $\{0\}$, $\{1,-1\}$,
$\{\infty\}$, with zero and infinity double. The map $Q_-$
is $Q_+$ followed by the automorphism $x\mapsto x/(x-1)$
of the tripod, so it has the same complete boundary preimage and
the same ramification support. Each restriction is therefore finite
\etale{} of degree two.

At $u=0$ the leading coefficients of $P,Q_+,Q_-$ are
$4,1,-1$, with local degrees $1,2,2$. The source tangent $4$
has common image $16$ for $P,Q_+$, and the source tangent $-4$
has common image $-16$ for $P,Q_-$. The finite \etale{} map $P$
identifies $\pi_1(V)$ with the required open subgroup of $E_\Q$.
Thus both parameters satisfy the original degrees-one-and-two test,
as well as its union over unequal degrees.

Finally, Example~\ref{ex-tangents-two} selects $s_2$ using open
maps, while $2\notin\{16,-16\}$. This proves strictness of the
finite \etale{} restriction. When $d=e$, the left side of
\eqref{eq-tangents-torsion} is zero; the example $p=q$ confirms
that no conclusion of this form follows.
\end{proof}

\section{Normal lines and completed splitting torsors}
\label{sec-tangents-lines}

We now pass from a cusp over a field to a boundary section over a
base. This section separates the line-bundle obstruction from the
subset of splittings given by its ordinary global frames.

For an abelian group $M$ write
$\wh M=\varprojlim_n M/nM$ and
$TM=\varprojlim_n M[n]$, with multiplication by $m/n$ as transition
from level $m$ to level $n$ in the second system. For unit groups
the first quotient is written multiplicatively. We use continuous
\etale{} cohomology of inverse systems, not the cohomology of the
inverse-limit sheaf on the small \etale{} site.

\begin{lemma}[The limiting Kummer calculation]
\label{lem-tangents-limits}
Let $S$ be a connected normal noetherian $\Q$-scheme. Set
$A_S=\Gamma(S,\mathcal O_S)^\times$, $P_S=\Pic(S)$ and
$B_S=H^2_{\et}(S,\G_m)$. There are exact sequences
\begin{align}
 0&\longrightarrow\wh{A_S}\longrightarrow
 H^1_{\cont}(S,T)\longrightarrow TP_S\longrightarrow0,
       \label{eq-tangents-limitone}\\
 0&\longrightarrow\wh{P_S}\longrightarrow
 \varprojlim_n H^2_{\et}(S,\mu_n)
       \longrightarrow TB_S\longrightarrow0.
       \label{eq-tangents-limittwo}
\end{align}
If the torsion subgroup of $P_S$ has bounded exponent, then
$TP_S=0$ and
\[
 H^1_{\cont}(S,T)=\wh{A_S},\qquad
 H^2_{\cont}(S,T)=\varprojlim_n H^2_{\et}(S,\mu_n).
\]
The one-prime assertions hold on any connected normal noetherian
scheme $S$ on which a fixed prime $\ell$ is invertible, with the
$\ell$-power inverse systems and bounded $\ell$-primary Picard torsion.
\end{lemma}
\begin{proof}
The finite \etale{} Kummer sequence gives
\begin{align*}
 0&\longrightarrow A_S/A_S^n\longrightarrow H^1(S,\mu_n)
          \longrightarrow P_S[n]\longrightarrow0,\\
 0&\longrightarrow P_S/nP_S\longrightarrow H^2(S,\mu_n)
          \longrightarrow B_S[n]\longrightarrow0.
\end{align*}
For $n\mid m$, the left transitions are quotient maps and the
right transitions are multiplication by $m/n$. The left systems
are surjective; their first derived inverse limits vanish.
Taking limits therefore gives the two exact sequences, with the
degree-one middle term initially written as
$\varprojlim_nH^1(S,\mu_n)$.

Use the cofinal sequence $n=r!$. Jannsen's comparison
\citep[equation~(3.1), p.~216; Kummer system~(3.27), p.~222]{jannsen}
is
\[
 0\longrightarrow\varprojlim{}^1 H^{j-1}(S,\mu_n)
 \longrightarrow H^j_{\cont}(S,T)
 \longrightarrow\varprojlim H^j(S,\mu_n)\longrightarrow0.
\]
The groups $H^0(S,\mu_n)$ are finite: a section is determined
at the generic point of the normal connected scheme and satisfies
a polynomial of degree $n$. Their inverse system is
Mittag--Leffler, so the degree-one derived limit vanishes.

Suppose the torsion of $P_S$ is killed by $h$. For fixed $n$,
the transition $P_S[m]\to P_S[n]$ is zero whenever $m/n$ is
divisible by $h$. For all sufficiently large such levels, the image
of $H^1(S,\mu_m)$ in $H^1(S,\mu_n)$ is therefore contained in
$A_S/A_S^n$, and it contains all of that group by surjectivity of
the unit transitions. These stabilized images prove the
Mittag--Leffler property in degree one and $TP_S=0$. This removes
the degree-two derived-limit term and proves the remaining
assertions. The $\ell$-power proof uses the cofinal transitions
with $m/n$ a sufficiently large power of $\ell$ and is identical.
\end{proof}

The finite Kummer sequence itself is a known input
\citep[Tag~03PL]{stacks}. Lemma~\ref{lem-tangents-limits} records
the limit hypotheses needed for this application. An \etale{}
$K(\pi,1)$ is a scheme whose cohomology with finite locally constant
coefficients is computed by its fundamental group. That hypothesis
alone does not remove every derived-limit term. The power completion
$\wh{A_S}$ need not be compact when its power quotients are infinite.

\begin{lemma}[Frames and section classes]
\label{lem-tangents-frames}
For a split extension $1\to T\to E\to G\to1$ with $T$
abelian, the $T$-conjugacy classes of continuous splittings form a
torsor under $H^1(G,T)$. If a trivial line bundle on $S$ supplies
such an extension through its punctured-line group, its global normal
frames act by the unit Kummer map
$A_S\to H^1(S,T)$. This action is injective when the function
field of $S$ is finitely generated over $\Q$.
\end{lemma}
\begin{proof}
Choose a splitting $s_0$. Every other splitting is uniquely
$s(g)=a(g)s_0(g)$, and the homomorphism condition is precisely
the continuous cocycle identity for $a:G\to T$. Conjugating by
$T$ changes $a$ by a coboundary. This gives the torsor of classes;
the raw splittings are described by cocycles, not by their cohomology
classes. Two normal frames have a unique ratio in $A_S$. At every
level their root towers differ by the Kummer cocycle of that ratio,
as in Lemma~\ref{lem-tangents-localmap}. Finite $\mu_n$-torsors
identify group and \etale{} cohomology in degree one; the finite
degree-zero invariant groups remove the inverse-limit obstruction.
Finally, embedding $A_S$ in the function field and applying
Lemma~\ref{lem-tangents-kummer} proves injectivity.
\end{proof}

\begin{example}[A one-prime local class outside the unit image]
\label{ex-tangents-oneprime}
Let $S_\ell=\Spec\Z[1/\ell]$ for a prime $\ell$. Its Picard
group is zero and its units are $\{\pm1\}\ell^{\Z}$. The
$\ell$-power form of Lemma~\ref{lem-tangents-limits} gives
\[
 H^1_{\cont}(S_\ell,\Z_\ell(1))\simeq
 \begin{cases}
 \Z_\ell,&\ell\ne2,\\
 \Z/2\Z\oplus\Z_2,&\ell=2.
 \end{cases}
\]
The valuation coordinate
$\alpha_\ell=(1-\ell^2)^{-1}\in\Z_\ell\setminus\Z$
is realized by the compatible Kummer classes of $\ell^{a_r}$,
where $a_r\equiv\alpha_\ell\pmod{\ell^r}$. It is not the
class of a global unit, whose valuation would be an integer.
Thus even when the line is trivial, its full local splitting torsor
is larger than its frame torsor. This is an $\ell$-primary statement
on $S_\ell$; it does not apply \etale{} Kummer theory to the
noninvertible primes on that scheme.
\end{example}

\section{The relative normalizer and the generic tangent}
\label{sec-tangents-relative}

This section identifies the relative group which carries the frame
torsor and proves that its geometric subset can be tested generically.
All normal and conormal conventions are fixed explicitly.

\begin{theorem}[Relative normal-line comparison]
\label{thm-tangents-relative}
Let $S$ be a connected smooth scheme of finite type over a field of
characteristic zero, let $X\to S$ be a smooth proper relative curve,
and let $D\subset X$ be finite \etale{} over $S$. Suppose the
geometric fibres of $U=X\setminus D$ are hyperbolic. Fix a boundary
section $g:S\to D$ and assume the exact sequence
\begin{equation}\label{eq-tangents-homotopy}
 1\longrightarrow\pi_1(U_{\bar s})\longrightarrow\pi_1(U)
       \longrightarrow\pi_1(S)\longrightarrow1.
\end{equation}
Let $V$ be the normal line of $g(S)$ in $X$, and let $V^\times$
be its complement of the zero section. With compatible tangential
base points, geometric cusp inertia $I\simeq T$ has an extension
\begin{equation}\label{eq-tangents-normalextension}
 1\longrightarrow I\longrightarrow\pi_1(V^\times)
       \longrightarrow\pi_1(S)\longrightarrow1,
\end{equation}
and tangential specialization induces an isomorphism
\[
 \pi_1(V^\times)\xrightarrow{\sim}N_{\pi_1(U)}(I)
\]
over $\pi_1(S)$ and on $I$. The tame formal-tube extension is
identified with these extensions as well.

At each level $n$, the image in $H^2_{\et}(S,\mu_n)$ of the
pushed-out extension class is the Kummer Chern class
$\delta_n(V)$, with the root-cover orientation specified in the proof.
Using the conormal line $V^\vee$ negates the class. If $S$ is an
\etale{} $K(\pi,1)$ and the torsion of $\Pic(S)$ has bounded
exponent, the same comparison holds in $H^2_{\cont}(S,T)$.
If $\Pic(S)$ is finitely generated, the extension splits exactly
when $V$ is trivial. A global normal frame then supplies a splitting,
and its change by a unit acts by the uncompleted unit Kummer map.
\end{theorem}
\begin{proof}
Deligne's relative tangential construction is an exact functor from
tame covers of $U$ to covers of the punctured normal line
\citep[\S15.19, p.~239; \S15.26, p.~242]{deligne}.
Every finite \etale{} cover of $U$ is tame along $D$ here: $X$ is
regular, $D$ is a relative normal-crossings divisor, and all residue
characteristics are zero. The local Kummer description and its
descent are the generalized Abhyankar lemma
\citep[Expos\'e~XIII, Propositions~5.2 and 5.5,
Corollaires~5.3 and 5.6]{sgaone}. The resulting map
\[
 \phi:\pi_1(V^\times)\longrightarrow\pi_1(U)
\]
is over $G=\pi_1(S)$ and on a geometric fibre is the cusp-inertia
map $I\to\pi_1(U_{\bar s})$.

The line bundle compactifies as a projective-line bundle with the
disjoint zero and infinity sections. The relative homotopy theorem
\citep[Expos\'e~XIII, Proposition~4.1 and second example~4.4]{sgaone}
therefore gives the right-exact sequence
\[
 I\longrightarrow\pi_1(V^\times)\longrightarrow G
       \longrightarrow1.
\]
Its allowed prime set is all primes in characteristic zero. The
first map is injective: its composite with $\phi$ is the cusp
injection into $\pi_1(U_{\bar s})$, followed by the injection
in \eqref{eq-tangents-homotopy}. This proves
\eqref{eq-tangents-normalextension}. In particular left injectivity
has been deduced using the explicitly assumed homotopy sequence,
not from right exactness alone.

The boundary section preserves the geometric conjugacy class of $I$.
For $h\in G$, choose a lift $e\in\pi_1(U)$. There is
$a\in\pi_1(U_{\bar s})$ with $eIe^{-1}=aIa^{-1}$, so
$a^{-1}e$ is in the normalizer. It follows that the normalizer
surjects onto $G$. Its geometric kernel is exactly $I$, by
geometric self-normalization in
Proposition~\ref{prop-tangents-packet}. This geometric assertion
holds over every algebraically closed field of characteristic zero:
descend the curve and its marked cusp to a finitely generated field
over $\Q$ and use invariance of the geometric fundamental group
under extension of algebraically closed fields
\citep[Expos\'e~XIII, Proposition~4.6]{sgaone}.
Since $I$ is normal in
$\pi_1(V^\times)$, the map $\phi$ takes values in this normalizer.
It induces the identity on their common kernel and quotient. Its
kernel is consequently zero; to lift a normalizer element, lift its
image in $G$ and correct by an element of $I$. Thus $\phi$ is
surjective as well. A continuous bijection of profinite groups is
a homeomorphism, proving the claimed isomorphism. Deligne's
relative formal-coordinate equivalence identifies the tame formal
tube with the same group.

We specify the Chern-class convention. Let normal frames $b_i$
have transitions $b_j=g_{ij}b_i$; if $v=x_i b_i=x_jb_j$,
then $x_i=g_{ij}x_j$. On \etale{} refinements choose
$h_{ij}^n=g_{ij}$. The standard fibre root covers $y_i^n=x_i$
are identified by $y_i=h_{ij}y_j$. Their defect on triples is
$h_{ij}h_{jk}h_{ki}\in\mu_n$. We use this root-cover action
as the identification $I/nI=\mu_n$ and the usual obstruction
class for the extension. The defect is precisely the Kummer
boundary of $V$.

Equivalently, the gerbe of lifts of $V$ through the $n$th-power
map on line bundles is the gerbe of fibrewise standard root
covers of $V^\times$. Its group-extension obstruction is the
pushout of \eqref{eq-tangents-normalextension}, and the preceding
calculation gives its image in \etale{} cohomology. An \etale{}
refinement or its associated hypercover computes this boundary;
no single Zariski cover is assumed to compute all of $H^2$.
Higher formal-coordinate terms have unique normalized roots by
Lemma~\ref{lem-tangents-localmap}. Dualizing the line inverts the
transitions and negates the class, as does reversing the inertia
orientation.

For an \etale{} $K(\pi,1)$, finite locally constant cohomology
agrees with group cohomology. Apply this to each $\mu_n$ and
use Lemma~\ref{lem-tangents-limits}; bounded Picard torsion removes
the degree-two derived limit. This proves the continuous comparison.

Finally suppose $\Pic(S)$ is finitely generated. A group splitting
kills each pushed-out extension class, and hence each
$\delta_n(V)$. The finite Kummer sequence implies
$[V]\in n\Pic(S)$ for every $n$. The intersection of these
subgroups in a finitely generated abelian group is zero, so $V$
is trivial. Conversely a normal frame is a section of
$V^\times\to S$ and induces a fundamental-group splitting.
Lemma~\ref{lem-tangents-frames} gives the stated unit action.
\end{proof}

\begin{corollary}[Arithmetic bases]
\label{cor-tangents-arithmeticbase}
In Theorem~\ref{thm-tangents-relative}, if $S$ is a connected smooth
scheme of finite type over $\Q$, the extension splits if and only
if $V$ is trivial. When it splits, its classes form a torsor under
$\wh{\Gamma(S,\mathcal O_S)^\times}$, and the global normal
frames give an injective subtorsor under
$\Gamma(S,\mathcal O_S)^\times$.
\end{corollary}
\begin{proof}
The Picard group of a normal scheme of finite type over an absolutely
finitely generated field is finitely generated
\citep[Proposition~6.1]{gjrw}. Apply
Theorem~\ref{thm-tangents-relative},
Lemma~\ref{lem-tangents-limits}, and
Lemma~\ref{lem-tangents-frames}. A connected smooth scheme over
$\Q$ is integral, so its function field is finitely generated over
$\Q$ and the required unit injectivity applies.
\end{proof}

\begin{theorem}[A generic tangent extends uniquely]
\label{thm-tangents-generic}
Keep the hypotheses of Theorem~\ref{thm-tangents-relative} and
suppose $S$ is integral and normal, with function field $K$
finitely generated over $\Q$. An $I$-conjugacy class $s$ of
sections of $\pi_1(V^\times)\to\pi_1(S)$ is induced by a
nowhere-zero global normal vector if and only if its pullback to
$G_K$ is induced by a vector in $V_K^\times(K)$. That global
vector is unique. No finite-generation hypothesis on $\Pic(S)$
is required for this equivalence.
\end{theorem}
\begin{proof}
The map $G_K\to G=\pi_1(S)$ is onto: a connected finite
\etale{} cover of a normal integral scheme has connected generic
fibre. The natural map of the generic and relative line extensions
induces the identity on $I$ and $G_K$, hence identifies
\begin{equation}\label{eq-tangents-genericpullback}
 \pi_1(V_K^\times)=\pi_1(V^\times)\times_GG_K.
\end{equation}
The same argument, using \eqref{eq-tangents-homotopy}, gives
$\pi_1(U_K)=\pi_1(U)\times_GG_K$.

A global vector clearly gives its generic vector. Conversely
suppose $s_K$ is induced by $v\in V_K^\times(K)$. On an affine
open $W$ trivializing $V$, choose a frame $b$ and write $v=xb$
with $x\in K^\times$. The difference between $s|_W$ and the
section from $b$ is a class in $H^1(\pi_1(W),T)$. At level $n$
it gives a class in $H^1(W,\mu_n)$ whose generic restriction is
$\kappa_{K,n}(x)$.

For a codimension-one point $w\in W$, the local ring
$A=\mathcal O_{S,w}$ is a discrete valuation ring. Its Picard
group is zero. Restricting the class to $\Spec A$ and applying
finite Kummer theory gives
\[
 x=a_n y_n^n,\qquad a_n\in A^\times,\quad y_n\in K^\times.
\]
Consequently $\ord_w(x)$ is divisible by every positive integer
and is zero. The normal-domain intersection theorem
\citep[Tag~031T]{stacks} shows that both $x$ and $x^{-1}$ belong
to $\mathcal O(W)$. Thus $v$ extends to a nowhere-zero section
on $W$. These extensions agree on overlaps because they agree in
the function field, and they give a global vector.

Its section class agrees with $s$ after restriction to $G_K$.
Inflation $H^1(G,I)\to H^1(G_K,I)$ is injective: if an inflated
cocycle becomes the coboundary of $a\in I$ on $G_K$, its value
on every lift of an element of $G$ is that same coboundary, so the
original cocycle already is a coboundary on $G$. The new global
vector therefore induces exactly $s$.

If two global vectors induce the same section, their ratio is a
unit in $\mathcal O(S)^\times\subset K^\times$ whose full
Kummer class is zero. Lemma~\ref{lem-tangents-kummer} forces the
ratio to be one. This proves uniqueness and the theorem.
\end{proof}

\section{Marked and unmarked relative diagrams}
\label{sec-tangents-marking}

We first explain how a generic arithmetic marking determines the
geometric subset, and then prove the failure after that marking is
omitted in Theorem~\ref{thm-tangents-unmarked}.

\begin{proposition}[Recognition from the generic arithmetic marking]
\label{prop-tangents-marked}
In Theorem~\ref{thm-tangents-generic}, suppose the profinite data
include the marked cusp inertia and the diagram
\begin{equation}\label{eq-tangents-marked}
 \pi_1(U)\longrightarrow G=\pi_1(S)
       \longleftarrow G_K\longrightarrow G_k,
\end{equation}
where $k$ is an identified number field, $K/k$ is a regular finitely
generated extension, and the last map is restriction. Within the
class of diagrams arising from this geometric situation, every
isomorphism of the marked data preserves the subset of splitting
classes induced by global nowhere-zero normal vectors. This gives
functorial determination of that subset.
\end{proposition}
\begin{proof}
We use only the isomorphism consequences of Mochizuki's full
profinite Hom theorems. The field theorem reconstructs $K$ from
$G_K\to G_k$ in the category of regular finitely generated
extensions of the identified field $k$
\citep[Theorem~B, p.~4; Theorem~17.1, p.~87]{mochizuki}.
For transcendence degree zero, $K=k$. These fields are sub-$p$-adic,
as required by the theorem. Its uniqueness statement means that
isomorphisms of the marked Galois groups come from the corresponding
field isomorphisms, with the stated inner ambiguity.

Form from \eqref{eq-tangents-marked} the fibre product
\[
 \Pi_K=\pi_1(U)\times_GG_K.
\]
The curve version of \eqref{eq-tangents-genericpullback} identifies
this with the arithmetic fundamental group of the generic
hyperbolic curve $U_K$. The curve Hom theorem
\citep[Theorem~A, p.~3; Theorem~16.5 and its full profinite
extension, p.~86]{mochizuki} reconstructs that curve over $K$.
The marked inertia determines its cusp in the smooth proper
completion. Consequently the normal line $V_K$ at that cusp and
the functorial tangential specialization of its rational vectors
are determined as well.

This yields the following concrete membership test. Choose any
$b\in V_K^\times(K)$ and let $s_b$ denote its section. Then
\begin{equation}\label{eq-tangents-genericcriterion}
 s\text{ is induced by a global normal vector}\quad
 \Longleftrightarrow\quad
 [s_K]-[s_b]\in\kappa_K(K^\times)\subset H^1(G_K,I).
\end{equation}
The forward implication is restriction. For the reverse implication,
a representative $a\in K^\times$ supplies the vector $ab$ at the
generic point, and Theorem~\ref{thm-tangents-generic} extends it
uniquely over $S$. Changing $b$ by an element of $K^\times$
translates the difference by an element of the same Kummer subgroup,
so the condition is independent of the choice.

Finally, an isomorphism of two realizations of
\eqref{eq-tangents-marked} first gives the field isomorphism and
then the curve isomorphism just described. The latter extends to
the smooth proper completions and carries the marked cusp to the
marked cusp. Its derivative bijects the nonzero normal vectors.
Naturality of tangential specialization identifies their section
classes. After the inertia representatives are aligned, the remaining
geometric inner ambiguity belongs to $I$, by
Proposition~\ref{prop-tangents-packet}, and disappears in
$I$-conjugacy classes. Thus it preserves
\eqref{eq-tangents-genericcriterion}, proving functoriality.
\end{proof}

The proposition assumes realizability in the stated geometric category.
It neither recognizes arbitrary profinite diagrams as realizable nor
gives a decision procedure using finitely many finite quotients. Its
field and curve reconstructions are the cited anabelian theorems;
the extension of a generic tangent is the additional argument of
Theorem~\ref{thm-tangents-generic}.

\begin{proof}[Proof of Theorem~\ref{thm-tangents-unmarked}]
Set $\Gamma=G_\Q$ and use $t=1$ to split the arithmetic sequence
of $S$. Its geometric group and arithmetic group are
\[
 A=\pi_1(S_{\overline\Q})=\Tate,\qquad G=A\rtimes\Gamma.
\]
The Kummer covers $v^n=t$, with the compatible points $v=1$
above $t=1$, identify the action of $\Gamma$ on $A$ with the
cyclotomic action. The geometric presentation is
\citet[Expos\'e~XIII, Corollaire~2.12]{sgaone}.
The constant tangent $b_0$ likewise gives
\[
 \pi_1(U_\Q)=\Delta\rtimes\Gamma,
       \qquad I\subset\Delta,
\]
with the cyclotomic action on $I$ and cusp normalizer
$I\rtimes\Gamma$.

The geometric K\"unneth theorem
\citep[Expos\'e~XIII, Proposition~4.6]{sgaone} gives a product
for the two smooth curves over $\overline\Q$. Here characteristic
zero allows all primes, and the dimension-one resolution hypothesis
of that statement holds. The arithmetic fundamental exact sequences
then identify
\[
 \Pi=\pi_1(S\times U_\Q)
      =\pi_1(S)\times_\Gamma\pi_1(U_\Q)
      =(A\times\Delta)\rtimes\Gamma.
\]
Since $A$ centralizes $\Delta$ and $N_\Delta(I)=I$,
\begin{equation}\label{eq-tangents-productnormalizer}
 N=N_\Pi(I)=(A\times I)\rtimes\Gamma=I\rtimes G.
\end{equation}
The $G$-action on $I$ factors through the cyclotomic action of
$\Gamma$. The reference section $s_0:G\to N$ has zero
$I$-coordinate.

Choose a profinite unit $\lambda\in\Zhat^\times$ with
\[
 \lambda_2=3\in\Z_2^\times,\qquad
 \lambda_\ell=1\quad(\ell\ne2).
\]
Multiplication by $\lambda$ on $A$ commutes with the cyclotomic
action. Hence
\[
 \begin{split}
 \Phi_G(a,g)&=(\lambda a,g),\\
 \Phi_\Pi(a,\delta,g)&=(\lambda a,\delta,g)
 \end{split}
\]
are continuous automorphisms, with inverses using $\lambda^{-1}$.
They commute with the projections and fix both $I$ and $\Gamma$
pointwise. They preserve the normalizer, either directly from
\eqref{eq-tangents-productnormalizer} or because they fix $I$.
They preserve the section from $t=1$ and satisfy
$\Phi_Ns_0=s_0\Phi_G$, so the reference tangent section is
preserved as a map of the diagram.

Identify $A$ and $I$ by their Kummer normalizations. Relative to
$s_0$, the vector $t b_0$ has cocycle
\[
 c_t(a,g)=a.
\]
At level $n$ this follows from the covers $v^n=t$: base inertia
acts through its tautological quotient $\mu_n$, and the chosen
section $t=1$ fixes $v=1$. The same formula also satisfies the
cocycle identity directly, since the two Tate modules have the
same action. Transport by the diagram automorphism sends a section
$s$ to $\Phi_Ns\Phi_G^{-1}$ and therefore sends $c_t$ to
\begin{equation}\label{eq-tangents-profinite-slope}
 c'_t(a,g)=\lambda^{-1}a.
\end{equation}

Every global nowhere-zero normal vector is $f b_0$ for
\[
 f\in\Q[t,t^{-1}]^\times=\Q^\times t^{\Z}.
\]
Indeed the difference between the highest and lowest powers of a
nonzero Laurent polynomial is additive under multiplication.
A unit and its inverse must both have difference zero.
Thus $f=c t^m$, with $c\in\Q^\times$ and $m\in\Z$.
Its Kummer cocycle restricts to $A$ as multiplication by $m$;
the constant factor restricts to zero there.

Restriction to $A$ is unchanged by $I$-conjugacy of sections,
because $A$ acts trivially on the abelian group $I$, so every
coboundary restricts to zero. If
\eqref{eq-tangents-profinite-slope} came from such an $f$, we
would have $m=\lambda^{-1}$ in $\Zhat$. Its $2$-adic component
would imply $3m=1$ in $\Z_2$ and hence in $\Z$, which is
impossible. The transported section is therefore not geometric.
This proves all the assertions of
Theorem~\ref{thm-tangents-unmarked}.
\end{proof}

\begin{corollary}[No functorial recovery of the missing marking]
\label{cor-tangents-no-unmarking}
On the class of diagrams in Theorem~\ref{thm-tangents-unmarked},
one cannot functorially recover a generic marking as in
Proposition~\ref{prop-tangents-marked} in a way that recovers the
geometric realization and lifts every isomorphism of the smaller
diagram. In particular those smaller data admit no
isomorphism-invariant rule selecting exactly the geometric tangents.
\end{corollary}
\begin{proof}
Such a recovery would lift $\Phi$ to an isomorphism of marked
generic diagrams. Proposition~\ref{prop-tangents-marked} would
then make its induced action preserve the geometric tangent subset,
contrary to Theorem~\ref{thm-tangents-unmarked}.
\end{proof}

The counterexample allows $G$ to move. It makes no assertion with
$G$ fixed pointwise, with its scheme realization fixed, or with
the generic arithmetic marking present. These are different inputs
to a recognition problem.

\section{Local arithmetic tests and their exact defects}
\label{sec-tangents-local}

This section computes two alternatives to the correspondence test:
local geometricity of a global Kummer class and gluing a family of
local classes. Their answers differ, and each needs its own support
condition.

\subsection{Everywhere locally geometric global classes}

\begin{proposition}[The completed unit defect]
\label{prop-tangents-unitdefect}
Let $K$ be a number field, and put $E=\mathcal O_K^\times$.
Let $\mathcal L_K\subset\wh{K^\times}$ consist of the classes
whose image in $\wh{K_v^\times}$ is in the ordinary group
$K_v^\times$ at each finite place and is in $\mathcal O_v^\times$
at all but finitely many finite places. Then
\begin{equation}\label{eq-tangents-unitdefect}
 \mathcal L_K=K^\times\wh E,
       \qquad\mathcal L_K/K^\times\simeq\wh E/E.
\end{equation}
In particular $\mathcal L_\Q=\Q^\times$.
If $\varepsilon\in E$ has infinite order and
$\alpha\in\Zhat\setminus\Z$, then
$\varepsilon^\alpha\in\mathcal L_K\setminus K^\times$.
\end{proposition}
\begin{proof}
At a finite place choose a uniformizer. Then
\[
 K_v^\times\simeq\Z\times\mathcal O_v^\times,
       \qquad
 \wh{K_v^\times}\simeq\Zhat\times\mathcal O_v^\times.
\]
The unit group is complete for its power quotients. Indeed a compact
abelian group maps onto the inverse limit of its power quotients by
compactness of compatible closed cosets. If it is profinite the
map is injective, because finite quotients separate points and each
finite quotient has finite exponent. Thus a completed local class
is ordinary exactly when its valuation is an ordinary integer;
the almost-all-unit condition says that those integers have finite
support.

Let $D_K=\bigoplus_{v\text{ finite}}\Z[v]$, and let
$P_K\subset D_K$ be its subgroup of principal divisors. The exact
sequence
\[
 1\longrightarrow E\longrightarrow K^\times
       \longrightarrow P_K\longrightarrow0
\]
splits as an abelian-group sequence because $P_K$ is free. It
therefore gives $\wh{K^\times}\simeq\wh E\times\wh{P_K}$
after a choice of splitting. The class group $D_K/P_K$ is finite
\citep[Theorem~4.4]{milneant}. If $h$ is its exponent, then
\[
 (hn)D_K\cap P_K\subset nP_K.
\]
It follows that the inclusion induces an injection
$\wh{P_K}\to\wh{D_K}$: an element trivial at every level of
$D_K$ is already trivial at level $n$ of $P_K$ by examining
level $hn$.

For $x\in\mathcal L_K$, its completed valuations form an
ordinary finite divisor $d\in D_K$. The image of $d$ in the finite
class group is zero, since the class-group map factors through
$D_K/hD_K$ and is zero on the completed principal divisors.
Hence $d$ is the divisor of some $a\in K^\times$.
The quotient $x/a$ has zero image in $\wh{D_K}$ and hence,
by the preceding injection and splitting, belongs to $\wh E$.
This proves one inclusion in \eqref{eq-tangents-unitdefect}.
Conversely the map from $E$ to each profinite unit group extends
to $\wh E$, because $E$ is finitely generated and its finite
quotients factor through power quotients. Thus every element of
$K^\times\wh E$ has the stated local properties. The intersection
$K^\times\cap\wh E$ is exactly $E$, by valuations, proving the
quotient formula.

Dirichlet's theorem gives $E\simeq\mu(K)\times\Z^r$.
The infinite-order unit $\varepsilon$ has a nonzero integral
coordinate vector $m$. If $\alpha m$ were an ordinary integral
vector, one nonzero coordinate would express $\alpha$ as a
rational number in $\Zhat$. But $\Q\cap\Zhat=\Z$: a
rational number with a denominator divisible by a prime is not
integral in that prime-adic component. Hence
$\alpha\notin\Z$ makes $\varepsilon^\alpha$ nonglobal, while
\eqref{eq-tangents-unitdefect} proves its local properties.
For $\Q$ the unit group is the finite group $\{1,-1\}$ and
is already complete, giving $\mathcal L_\Q=\Q^\times$.
\end{proof}

\begin{example}[More than one unit direction]
\label{ex-tangents-unitdirections}
Let $K=\Q(\sqrt2,\sqrt3)$, put
$\varepsilon=1+\sqrt2$ and $\eta=2+\sqrt3$, and let
$e_2\in\Zhat$ have $2$-adic component one and all other
components zero. Proposition~\ref{prop-tangents-unitdefect} makes
$\eta^{e_2}$ everywhere locally geometric with the stated support
condition, but nonglobal. It cannot equal
$\varepsilon^\alpha$ for any $\alpha\in\Zhat$.
Indeed the norm to $\Q(\sqrt3)$ sends $\varepsilon$ to $-1$
and $\eta$ to $\eta^2$. Such an equality would make
$\eta^{2e_2}$ torsion in the completed unit group. Its nonzero
$2$-adic coordinate in the free unit lattice gives it infinite
order, a contradiction. Thus powers of one fixed unit do not
exhaust the defect. Formula~\eqref{eq-tangents-unitdefect}
includes every unit direction and the ordinary $K^\times$ factor.
\end{example}

\begin{proposition}[The associated idele component]
\label{prop-tangents-connectedcomponent}
Let $x\in\mathcal L_K$. Use its ordinary local representatives
at finite places, and choose archimedean representatives with its
Kummer signs at the real places. The resulting idele class belongs
to the connected identity component of the idele class group.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop-tangents-unitdefect}, multiply by a
principal idele to reduce to $x\in\wh E$. Ordinary units are
dense in $\wh E$, and their images converge to those of $x$
in the product of all finite-place unit groups and the finite
real-sign group. Take a net of such units $\varepsilon_i$; it
eventually has the chosen signs at every real place. Form ideles
whose finite components are $\varepsilon_i$ and whose
archimedean components are the fixed chosen representatives for
$x$. They converge to the desired idele, since all finite
components lie in the compact product of the unit groups.
After division by the principal idele of $\varepsilon_i$, their
classes are represented by positive real components and nonzero
complex components alone. This archimedean group is connected,
so these classes lie in the connected identity component. That
component is closed, and the limiting class lies there also.
Changing positive archimedean magnitudes or multiplying by an
ordinary principal idele does not affect the conclusion.
\end{proof}

No canonical positive archimedean magnitudes are assigned to a
completed Kummer class in this proposition. Only its finite local
representatives and real signs have been prescribed.

\subsection{Gluing local classes over the rationals}

Let $\mathbb I_\Q=\A_\Q^\times$ denote the idele group.
Its power completion is an inverse limit of abelian groups; the
following statement does not identify different possible topologies
on an infinite power quotient.

\begin{proposition}[The rational idelic obstruction]
\label{prop-tangents-ideles}
There is a canonical isomorphism of abelian groups, using the real sign,
\begin{equation}\label{eq-tangents-ideles}
 \varprojlim_n\mathbb I_\Q/(\mathbb I_\Q)^n
       \simeq\wh{\Q^\times}\times\Zhat^\times.
\end{equation}
A family of local completed Kummer classes $(b_v)_v$ is in its
image in $\prod_v\wh{\Q_v^\times}$ if and only if, for every
$n$, only finitely many finite primes have nonzero valuation modulo
$n$. For such a family, let $a\in\wh{\Q^\times}$ have its
real sign and completed valuations. Its second coordinate is
\begin{equation}\label{eq-tangents-idelicunit}
 u=(u_p)_p\in\prod_p\Z_p^\times=\Zhat^\times,
       \qquad u_p=b_p\operatorname{res}_p(a)^{-1}.
\end{equation}
For local cusp-section classes at one fixed rational cusp, with one
common rational tangent as origin, these classes are restrictions
of a global cusp-section class if and only if $u=1$.
That global class is unique.
\end{proposition}
\begin{proof}
For an idele $b$, set
\[
 q=\sgn(b_\infty)\prod_p p^{v_p(b_p)}\in\Q^\times.
\]
The product is finite. There is then a unique expression
\[
 b=q\,u\,r,\qquad
 u\in\prod_p\Z_p^\times,\quad r\in\R_{>0},
\]
where $u$ has archimedean component one and $r$ has all finite
components one. Namely $u_p=b_p/q$ and $r=b_\infty/q>0$.
This is a product decomposition of abelian groups, and also of the
usual topological groups when $\Q^\times$ has the discrete
topology. The positive real factor is divisible. The compact
profinite unit factor equals its power completion by the closed-coset
argument used in Proposition~\ref{prop-tangents-unitdefect}.
Taking power quotients and their inverse limit gives
\eqref{eq-tangents-ideles} as an isomorphism of abelian groups.

At level $n$ an idele has finitely supported valuations modulo $n$.
Conversely any family of local classes with that property has an
idele representative: at the other primes choose unit representatives,
and choose the required real sign when $n$ is even. If an idele
is an $n$th power at every place, choose a local root at each
place. At almost every finite prime the idele is a unit, so every
chosen root is a unit. These roots form an idele. Thus the local
map on $n$th-power quotients is injective, and its image is
exactly the stated set. Taking inverse limits proves the criterion;
compatibility of the local classes gives compatibility of the unique
global idele classes at each level.

The first coordinate $a$ is determined by its sign and its prime
valuations. Explicitly
$\Q^\times=\{\pm1\}\times\bigoplus_p\Z$, so completed
exponents form families in $\Zhat$ which are finitely supported
modulo each $n$. These are exactly the valuation families just
described. Dividing $b_p$ by $\operatorname{res}_p(a)$ leaves
valuation zero, hence an element of $\Z_p^\times$, giving
\eqref{eq-tangents-idelicunit}. This proves uniqueness of both
coordinates.

Under a common rational tangent origin, cusp-packet restriction is
the Kummer restriction map. A global class has idele coordinate
$(a,1)$, and every such coordinate supplies the required global
class. Proposition~\ref{prop-tangents-packet} makes the same
criterion valid after passing to full arithmetic section classes.
Changing the common tangent origin by $q\in\Q^\times$ changes
$a$ by $q$ and leaves $u$ unchanged. This proves the gluing
criterion and its uniqueness.
\end{proof}

\begin{example}[The support condition and the real sign]
\label{ex-tangents-idelicfailures}
At each finite prime $p$, take the ordinary local class $b_p=p$
and take real sign $+1$. These give compatible Kummer classes for
all moduli. Their valuations are one at every prime, so already
modulo two the support is infinite. They do not belong to the
completed idele group in Proposition~\ref{prop-tangents-ideles}.
Thus compatibility at each place does not imply the required global
support condition. If one instead omits the real place, the pairs
$(a,u)$ and $(-a,-u)$ give the same finite local products. The
real sign is what distinguishes them and makes the two factors
unique.
\end{example}

\subsection{Specialization of a point towards a cusp}

\begin{proposition}[The leading coefficient of specialization]
\label{prop-tangents-specialization}
Let $K$ be finitely generated over $\Q$, and let a smooth proper
marked curve over $K[[\pi]]$ have a boundary section. Suppose a
point over $K((\pi))$ extends to the boundary with local expression
\[
 z=a\pi^d(1+h),\qquad
       a\in K^\times,\quad d>0,\quad h\in\pi K[[\pi]].
\]
Specialization using the splitting of $G_{K((\pi))}\to G_K$
which fixes compatible roots of $\pi$ gives the cusp class
$\kappa_K(a)$. Replacing $\pi$ by
$b\pi(1+h')$, where $b\in K^\times$ and
$h'\in\pi K[[\pi]]$, replaces it by
$\kappa_K(ab^{-d})$. Every ordinary tangent class occurs in
this manner in a constant smooth marked family.
\end{proposition}
\begin{proof}
The uniformizer splitting acts on coefficients through $G_K$ and
fixes compatible roots of $\pi$. The factor $1+h$ has a unique
$n$th root with residue one for every $n$, by the coefficient
recursion in Lemma~\ref{lem-tangents-localmap}. In the root tower
of $z$, only the roots of $a$ therefore contribute a Kummer
cocycle. The tangential specialization functor and tame
specialization of the marked smooth pair identify this with the
cusp packet of the special fibre
(\citealp[\S15.26]{deligne};
\citealp[Expos\'e~XIII, \S\S4--5]{sgaone}).
For the new uniformizer the leading coefficient is $ab^{-d}$;
the remaining formal units still have their normalized roots.
Finally, in a constant family choose a formal parameter at the
cusp and the point $z=a\pi$. This formal local map gives a
$K[[\pi]]$-point on a sufficiently small affine neighbourhood;
its generic point is off the boundary. It realizes the tangent
parameter $a$ and proves the last assertion.
\end{proof}

\section{Scope and remaining questions}
\label{sec-tangents-open}

The correspondence criterion answers Grothendieck's geometric
splitting question for the arithmetic tripod over a number field,
using the full group and two open homomorphisms. It does not give
a formula involving only automorphisms of the tripod, or only the
two entries of a Grothendieck--Teichm\"uller pair. The precise
finite \etale{} replacement in
Theorem~\ref{thm-tangents-finite} is too restrictive, but a
different automorphism-only characterization is not excluded by
that theorem. Over a general number field, the proof establishes
the necessary set $16\mu(K)$; the subset realized by finite
\etale{} correspondences over that field is a further question.

For relative curves the positive result uses an injective geometric
homotopy sequence and, for functorial recognition, a generic
arithmetic marking over an identified number field. Theorem~\ref{thm-tangents-unmarked}
shows that this marking cannot be recovered functorially from the
specified smaller diagram with arbitrary base-group automorphisms.
It leaves open recognition problems with other additional base data.
Neither relative result asserts the corresponding statement for an
arbitrary fibration or for wild boundary covers in positive
characteristic.

All results proved in the body use established cited inputs at their
stated scope. There is no local or global section-surjectivity
conjecture among those inputs. The ordinary tangent subset is only
part of the cusp packet and, in turn, cusp packets are only part of
the full section set.

\subsection*{Method and records}

The mathematics and text are AI-produced by GPT-6 Astra
(OpenAI, ChatGPT Pro mode; 30 November 2026).
The printed proofs were checked with their stated dependencies,
and the exact primary-source statements and versions used were
matched. Separate instances of the same model reconstructed
Theorems~\ref{thm-tangents-twohom}, \ref{thm-tangents-finite},
and~\ref{thm-tangents-unmarked} from their formal statements before
reading the corresponding proofs. The reconstruction of
Theorem~\ref{thm-tangents-finite} was permitted to use
Theorem~\ref{thm-tangents-twohom} as a stated input. These are
same-model checks, not independent model families or formal
proof-assistant verification. The deep Hom and cusp-packet theorems
are established literature inputs and were not re-proved. Before posting, on 30 November 2026, Claude Opus~5.5 (Anthropic) at effort
max read every proof and every page, compared the question with the
transcription of the manuscript page, opened the marked Belyi theorem,
and recomputed the rational functions and the expansion of lambda. No human
has checked this paper.

The original text, arguments and programs are dedicated to the public
domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0}.
The program \emph{Tangent correspondence checks} gives exact symbolic
checks of the displayed rational functions, their boundary fibres,
ramification and local coefficients. It and the detailed proof and
source records are available through the
\href{\workbenchurl}{workbench}. All mathematical proofs used here
are in the paper; the computations only check its explicit examples.
The index of the records is at \url{\recordurl}.

\end{document}